\documentclass[a4paper,11pt]{article}
\usepackage[margin=27mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,graphicx,fancyhdr}
\usepackage[small,labelfont=bf,labelsep=period]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,68,93}
\usepackage[pdfencoding=auto,colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Arithmetic worldsheet weights and electric propagation in SU(3) lattice gauge theory},pdfauthor={Luka Buttigan}}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\FF}{\mathbb F}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}

\newcommand{\Ree}{\operatorname{Re}}
\newcommand{\Imm}{\operatorname{Im}}

\newcommand{\av}[1]{\langle #1\rangle}

\newcommand{\Zt}{Z_\theta}

\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{flushleft}
{\sffamily\bfseries\fontsize{21}{24}\selectfont Arithmetic worldsheet weights and electric\\[2pt] propagation in SU(3) lattice gauge theory\par}
\medskip
{\large Luka Buttigan}\par
\small Independent researcher\par
\href{mailto:luka.buttigan@outlook.com}{luka.buttigan@outlook.com}
\end{flushleft}

\noindent\textbf{Abstract.}
A lattice worldsheet can cover a square repeatedly in either orientation.
We ask how much information is needed to weight those visits and to
propagate them in time. For the special unitary group SU(3), all Wilson
plaquette integrals with polynomial insertions are rational combinations
of the unmarked integral and its first two derivatives. We prove that
three functions are necessary. Giving opposite phases to the two
orientations generally raises the minimum to four. A single elliptic
period determines the Taylor coefficients and the colour projections
that join the sheets. For a specified K3 surface we recover that period
from labelled point counts, or from the lifted equation at one odd prime.
We then construct a rational electric step supported on the identity and
one other conjugacy class. Matching the loss of a fundamental strand and
moving with probability four fifths gives second-order agreement with
the Wilson electric transfer at fixed positive time, uniformly in the
number of links and all representation labels. No rule supported on real
traces can improve this order at the same fundamental loss. We give
a sufficient condition for the upper bound to survive noncommuting
interactions and apply it to a walk model with hopping and magnetic
squares.


\section{A question about one square}\label{sec:intro}

Suppose a lattice calculation already gives the partition function of one
square as a function of its coupling. How much more work does it take to put
a loop around the square? For one fundamental loop we can differentiate the
partition function. For a loop in a higher representation it is less clear
whether differentiation suffices. Differentiating adds the two orientations
of a loop, and a measurement can ask for them separately.

Let $U$ be the ordered product of the link matrices around the square. Use
probability Haar measure on $\SU(3)$ and put
\[
 X=\Tr U,\qquad Y=\Tr U^{-1}=\overline X,\qquad s=X+Y.
\]
A worldsheet in this paper is a collection of oriented plaquette copies
with specified contractions along their shared links. A plaquette is one
elementary square. We begin with the weight of a single plaquette and
use the unnormalised convention $Z(t)=\int\ee^{ts}\dd U$. The usual Wilson
coupling is $\beta=6t$, with an optional overall factor $\ee^{-\beta}$ per
square \cite{Wilson:1974sk}. Reversal preserves Haar measure, so the two
fundamental loops each have integral $Z'/2$. The adjoint loop, which carries
the character $XY-1$, gives a more instructive example. It gives
\begin{equation}
 \int (XY-1)\ee^{ts}\dd U
    =Z''-(3-4/t)Z'-10Z .
 \label{eq:adjoint}
\end{equation}
Here and below values at zero are taken by continuity. The second derivative inserts $(X+Y)^2$, so it mixes two forward loops,
two backward loops and a loop of each orientation. The other terms in
\eqref{eq:adjoint} remove the unwanted contributions. All polynomial loop insertions admit a reduction
to this same list of three functions.

\subsection{Which functions are counted?}

To distinguish the orientations, give a forward loop a phase $u=\ee^{\ii\theta}$
and a backward loop the inverse phase. We keep $\theta$ real and fixed.
Write
\begin{equation}
 a=uX,\qquad b=u^{-1}Y,\qquad S=a+b,\qquad
 \av{P}=\int P(a,b)\ee^{tS}\dd U,\qquad \Zt=\av{1}.
 \label{eq:setup}
\end{equation}
We ask for linear combinations with coefficients rational in $t$, allowing
complex constants. A separate constant fitted at each value of $t$ would
make this question empty. The rank below is the dimension of the span of
the functions $\av P$ over $\CC(t)$.

\begin{theorem}[Number of independent weights]\label{th:rank}
The rank is three if $\sin(3\theta)=0$ and four otherwise.
In either case $\Zt$ and its successive derivatives up to one less than the
rank form a basis. The rank is unchanged if one allows arbitrary polynomials
in entries of $U$ and their complex conjugates.
\end{theorem}

There is a useful qualification concerning denominators. For the Wilson
weight, coefficients can be chosen to be Laurent polynomials in $t$.
At a general angle the first four derivatives starting at order zero may
introduce a pole away from zero. We identify the exceptional coupling and
show that one more derivative removes the pole.

We then ask which arithmetic data are needed to start the calculation.
In section~\ref{sec:elliptic} we describe a distribution on real traces.
Two elliptic integrals suffice for all insertions at a fixed trace.
After integration over the trace, a single power series at a nodal
fibre suffices for all the moments, even for the phase-dependent weights.
Sections~\ref{sec:counts} and~\ref{sec:surfaces} give the point-count
algorithm and its use at a link shared by several sheets.

The final question is dynamical. If a sheet is propagated in many short
steps, how closely can a rule with rational multipliers reproduce the
Wilson electric step? Theorem~\ref{th:strip} gives a sharp error bound.
The first obstruction is an observable already present in the
one-plaquette problem, the square of the imaginary trace.
Theorem~\ref{th:bands} explains why the error bound survives
changes of the colour label along the history.

\subsection{Relation to earlier calculations}

Invariant integration and two-source integrals on $\SU(3)$ have a long
history \cite{Creutz:1978ub,Eriksson:1980rq,Carlsson:2003wx}.
Uhlmann, Meinel and Wipf derived the two Ward identities and the
third-order diagonal equation used here
\cite[section 4.1, equations (48), (49) and (56)]{Uhlmann:2006ze}.
The determinant and character methods of
\cite{Carlsson:2003wx,Borisenko:2018csw} provide other ways of computing these
integrals. For integration by parts on general compact groups see
\cite{Diez:2022hpc}. An upper bound from a differential equation for $Z$ alone
leaves two questions. Does the same list of derivatives cover every
insertion? Can a shorter list work for the particular solution selected
by Haar measure? Theorem~\ref{th:rank} answers both questions for each real angle.

The use of representation labels on plaquettes and invariant tensors on
links is standard in dual lattice gauge theory
\cite{Oeckl:2000hs,Cao:2023uqm,Lemoine:2026ika}. Our application concerns
the local functions that enter such a sum. The number of independent
functions on one square puts no bound on the number of intermediate
representations a lattice needs. The unweighted link projection
used below is classical. Our claim concerns the minimum number of
coupling functions, the determination of their coefficients from
one marked period, and the precision needed for that determination.

\section{Reduction by integration by parts}\label{sec:ward}

\subsection{A recurrence that stops}

The algebra of polynomial class functions on $\SU(3)$ is generated by
$X,Y$. Indeed, on a diagonal matrix these are the first two elementary
symmetric functions of the eigenvalues and the third is one. Negative
powers can be removed using the product-one constraint. Conjugation
averaging any polynomial in matrix entries and their conjugates gives a
polynomial class function without changing its integral in
\eqref{eq:setup}. Conversely, irreducible characters span this algebra
\cite{Fulton:2004uyc}. Thus the question is equivalent to counting the
functions required by all the character weights.

Write $M_{ij}=\av{a^i b^j}$, $x=1/t$, $c=u^3$ and $d=c^{-1}$.
Our first step is to reduce every $M_{ij}$ to the four moments
\begin{equation}
          Z_\theta,\qquad M_{10},\qquad M_{01},\qquad M_{11}.
 \label{eq:four}
\end{equation}
Use the bi-invariant metric $-\Tr(HK)$ on the Lie algebra of
anti-Hermitian traceless matrices. Extend the gradient pairing bilinearly.
An orthonormal basis $T_j$ satisfies
$\sum_j(T_j)_{kl}(T_j)_{mn}=-\delta_{kn}\delta_{lm}+
\delta_{kl}\delta_{mn}/3$, by subtracting the scalar direction from the
full unitary algebra. Differentiating a trace along $U\exp(\epsilon T_j)$
therefore gives
\[
 -3\Delta a=8a,\qquad -3\nabla a\cdot\nabla a=2a^2-6cb,\qquad
 -3\nabla a\cdot\nabla b=ab-9.
\]
For the middle identity use $\Tr U^2=X^2-2Y$.

Integrate the divergence of $a^i b^j\ee^{tS}\nabla a$ on the compact group.
Collecting the terms of largest total degree gives
\begin{align}
 2 M_{i+2,j}+M_{i+1,j+1} &= L_{ij}, \label{eq:ward}\\
 L_{ij} &=6c M_{i,j+1}+9M_{ij}
 -x\big[(2i+j+8)M_{i+1,j}\nonumber\\
 &\hspace{35mm}{}-6ic M_{i-1,j+1}-9jM_{i,j-1}\big].\nonumber
\end{align}
Here $i,j$ are integers and a term with zero prefactor is omitted.
Using $\nabla b$ gives the reflected relation
$2 M_{i,j+2}+M_{i+1,j+1}=R_{ij}$, with indices and $c,d$ exchanged.

Why do these identities suffice? At any degree at least three, the two
neighbouring mixed moments $M_{i+2,j+1}$ and $M_{i+1,j+2}$ are the
solution of a system with rows $(2,1)$ and $(1,2)$ and right sides
$L_{i,j+1}$ and $R_{i+1,j}$. Every term on the right has lower degree.
These pairs cover all mixed moments at that degree. The two pure powers
then follow from \eqref{eq:ward} and its reflection. At degree two the
same equations leave $M_{11}$ free. This proves \eqref{eq:four} by
induction, with coefficients in $\CC[x]$.

\subsection{Replacing the four moments by derivatives}

Write $Z=\Zt$ temporarily. Differentiating an integral inserts $a+b$.
For example, adding the two equations at degree two gives
\begin{equation}
 Z''=9Z+(3d-4x)M_{10}+(3c-4x)M_{01}+M_{11}.
 \label{eq:zsecond}
\end{equation}
At $c=d$ the distribution of $(a,b)$ is symmetric. The change of
variable $U\mapsto u^{-2}U^{-1}$ belongs to $\SU(3)$ because $u^6=1$.
Hence $M_{10}=M_{01}=Z'/2$. This proves the claimed upper bound of
three and, at $\theta=0$, gives \eqref{eq:adjoint}.

Away from this symmetry we must recover the missing difference
$W=M_{10}-M_{01}$. Put $h=c+d$ and $v=c-d$. The following
combination measures precisely that difference.
\begin{align}
 R={}& Z'''-(h/2-10x)Z''
 -(27+hx-20x^2-3h^2/4)Z' \nonumber\\
 &{}-(18h+60x)Z
   =v(x+3h/4)W . \label{eq:recover}
\end{align}
For a check using only first derivatives, the column in \eqref{eq:four}
satisfies $M'=B M$ with
\begin{equation}
 B=\begin{pmatrix}
 0&1&1&0\\
 9/2&-4x&3c&1/2\\
 9/2&3d&-4x&1/2\\
 9h+6x&9-8dx&9-8cx&-h-6x
 \end{pmatrix}.
 \label{eq:matrixB}
\end{equation}
The last row comes from adding the two mixed equations at degree three.
Differentiate \eqref{eq:zsecond}, use $x'=-x^2$ and substitute
\eqref{eq:matrixB} to obtain \eqref{eq:recover}. When $v\ne0$, recovery
of $W$ in $\CC(t)$ now gives both orientations and then $M_{11}$.

At $\theta=0$ the difference term drops out and we recover
the known equation \cite{Uhlmann:2006ze}
\begin{equation}
 t^2 Z'''+t(10-t)Z''-2(12t^2+t-10)Z'-12t(3t+5)Z=0.
 \label{eq:known}
\end{equation}
The derivation also indicates exactly what can go wrong in using the
first four derivatives as a numerical basis.

\begin{prop}[Removal of the extra pole]\label{prop:regular}
For $v\ne0$ and $h\ne0$, the derivatives of orders zero through three
fail to generate all insertions over $\CC[t,t^{-1}]$. Those of orders
zero through four suffice. The only extra pole of the first formula
is at $t=-4/(3h)$. When $v\ne0$ and $h=0$ the first four functions
already suffice over this Laurent ring.
\end{prop}
\begin{proof}
The determinant of the change of rows from \eqref{eq:four} to
$Z,Z',Z'',Z'''$ is $2v(x+3h/4)$. Independence over $\CC(t)$,
proved next, makes the coefficients in this change of basis unique.
When $vh\ne0$ this determinant is a nonunit of the Laurent ring.
In particular the coefficient of $Z'''$ in the expression for $W$ has
a pole at the indicated point. The integral is entire there.
Subtracting the second and third rows of \eqref{eq:matrixB} gives
$W'=(-4x-3h/2)W+3v Z'/2$. Differentiating \eqref{eq:recover} yields
\[
 vx^2 W=(-4x-3h/2)R+(3v^2/2)(x+3h/4)Z'-R' .
\]
This eliminates the unwanted division. For $h=0$ the determinant
was already a unit.
\end{proof}

\section{Why a shorter list cannot work}\label{sec:lower}

An equation of order four may have a solution that satisfies an equation
of order two. We must therefore test the Haar integral itself.
We use two tests. The first counts distinct oscillations on the imaginary
coupling axis. The second uses the power series when two oscillations merge.

\subsection{The critical values}

Set $G=uU$. Translating $U$ along a traceless anti-Hermitian matrix
shows that $S$ is stationary precisely when the imaginary parts of the
three eigenvalues of $G$ are equal. A horizontal line cuts the unit
circle in at most two points. This gives the following list.

\begin{enumerate}
\item All three eigenvalues agree. Then $U$ is one of the three centre
elements. The values of $S$ are $6\cos(\theta+2\pi k/3)$ for $k=0,1,2$.
\item Two eigenvalues agree. Write the repeated one as $\zeta$.
The remaining one is $-\bar\zeta$. Their product is $-\zeta=c$, so
the eigenvalues are $-c,-c,d$. The value of $S$ is $-h$. If the two
points are different, their conjugacy class has real dimension four.
\end{enumerate}

At a centre with $G=\ee^{\ii\alpha}I$, the second derivative on a path
$G\exp(\ii\epsilon H)$ is $-2\cos\alpha\,\Tr H^2$ for $H$ Hermitian
and traceless. At $\operatorname{diag}(-c,-c,d)$ a normal direction
has the form $\operatorname{diag}(H_2+r I_2,-2r)$ with $\Tr H_2=0$.
There the second derivative equals
\[
 2\Ree(c)\big(\Tr H_2^2-2r^2\big).
\]
Thus all the critical sets have nondegenerate normal Hessians if
$h\ne0$. Indeed a centre with $\cos\alpha=0$ would have
$\cos3\theta=0$. A centre and the four-dimensional class can have
the same critical value only if $3\cos\alpha=-\cos3\alpha$, which
again forces $\cos\alpha=0$. Two distinct centres give equal values
precisely when $v=0$.

\begin{figure}[tb]
\centering
\includegraphics[width=.94\linewidth]{angles.pdf}
\caption{Critical values of the trace in a moving direction. Left, the
possible traces $X$ form a deltoid. The projection $S=2\Ree(uX)$
reads the position along the arrow, up to scale. Right, the three solid
curves give centre values. The dashed curve comes from the repeated
eigenvalue orbit. At $\theta=\pi/6$ a centre meets the orbit. At
$\theta=0$ two centres have equal values.}
\label{fig:angles}
\end{figure}

For $t=\ii R$ with $R\to+\infty$, apply stationary phase to each
$Z^{(j)}$, whose amplitude is $S^j$. The usual stationary-phase
theorem in the normal variables \cite[chapter VII]{H_rmander_2003},
with a partition of unity along each compact critical set, gives
the contribution at critical value $\sigma$ in the form
\begin{equation}
 \ee^{\ii R\sigma}R^{-k_\sigma/2}
 \left(A_\sigma\sigma^j+\sum_{\ell=1}^{L}A_{\sigma,j,\ell}R^{-\ell}
       +O(R^{-L-1})\right) .
 \label{eq:stationary}
\end{equation}
Here $k_\sigma$ is the codimension, eight at a centre and four at the
other orbit. For $j=0$ the leading coefficient is a phase times an
integral of a strictly positive density. It is nonzero. Centres at the
same value have the same Hessian signature and their contributions add.

Suppose $\sum_{j=0}^m p_j(t) Z^{(j)}(t)=0$ for polynomials $p_j$
of maximum degree $D$. Let $P(z)=\sum_j [t^D]p_j(t)\,z^j$.
The expansion forces $P(\sigma)=0$ at every distinct critical value.
To justify this when the leading powers differ, start at the highest
power of $R$ in the sum. A finite sum of distinct real frequencies
that tends to zero has every coefficient zero, by averaging against
each opposite frequency on $[T,2T]$. Remove that power and repeat
down to $D-4$. At each frequency its first possible coefficient is
$\ii^D A_\sigma P(\sigma)$. Thus $m$ is at least four if $v\ne0$ and
at least three if $v=0$. Clearing denominators gives the same conclusion
for rational coefficients.

\subsection{The collision of two critical values}

Here $h=0$ and $v^2=-4$. Formula \eqref{eq:recover} and the equation
for $W'$ give, with $\vartheta=t\,\mathrm d/\mathrm dt$,
\begin{equation}
 \vartheta(\vartheta+2)(\vartheta+3)(\vartheta+4)Z
       =3t^2(3\vartheta+8)(3\vartheta+10)Z .
 \label{eq:euler}
\end{equation}
The integral is even. For example $U\mapsto -u^{-2}U^{-1}$ sends
$S$ to $-S$ and has determinant one in this case.
Write $Z=\sum_{n\ge0}a_n t^{2n}$. Equation~\eqref{eq:euler} gives
\begin{equation}
 \frac{a_n}{a_{n-1}}=\frac{N(n)}{D(n)}
  =\frac{27(n+1/3)(n+2/3)}
    {4n(n+1)(n+3/2)(n+2)} .
 \label{eq:ratio}
\end{equation}
The same coefficients follow on setting the sum of the cubed source
parameters to zero in \cite[equation (9)]{Carlsson:2003wx}. They are
all nonzero.

If an equation of order at most three held, clear denominators and
replace each $t^j(\mathrm d/\mathrm dt)^j$ by a falling factorial
in $\vartheta$. Split into even and odd powers of $t$ and remove a common
power from a nonzero part. We obtain
$\sum_{j=0}^m t^{2j}P_j(\vartheta)Z=0$ with $\deg P_j\le3$ and
$P_0\ne0$. The coefficient of $t^{2n}$ divided by $a_n$ gives
\[
 P_0(2n)+\sum_{j=1}^m P_j(2n-2j)
              \prod_{\ell=0}^{j-1}\frac{D(n-\ell)}{N(n-\ell)}=0 .
\]
This holds for all sufficiently large integers and hence as a rational
identity. None of the four roots of $D$ is a root of a shifted numerator
$N(n-\ell)$. Substitution of each of the four roots forces the cubic
$P_0(2n)$ to vanish identically, a contradiction.
This completes the proof of theorem~\ref{th:rank}.

\subsection{What changes at the special directions}

The two coincidences in figure~\ref{fig:angles} have different effects.
On a reflection axis the two orientations become interchangeable,
and one function disappears. At the other collision a stationary point
becomes degenerate, but no function disappears. For a numerical
calculation one must also distinguish these angular coincidences from
the isolated removable pole in proposition~\ref{prop:regular}. For example, at $\theta=\pi/4$ the four critical values are
distinct and there is a pole in the reduction at the positive coupling
$t=2\sqrt2/3$. The fourth derivative removes it. At $\theta=\pi/6$
two critical values merge but the four functions remain independent
and the pole is absent.
\section{What remains at fixed real trace}\label{sec:elliptic}

Suppose the real part of the unrotated trace is known but the imaginary
part has been integrated out. Which moments of that missing coordinate
are independent? This question leads to an elliptic curve and explains
why the arithmetic input later suffices even for oriented weights.

\subsection{The curve and the measure}

Let the eigenvalues be $x,y,z_0$ with $xyz_0=1$, and use
$z=(X-Y)^2$. Unlike $z_0$, the variable $z$ is real and nonpositive
on the compact torus. Set
\begin{equation}
 r=s+3,\qquad C=r^2+18r-27,\qquad D=(r-9)^3(r-1),\qquad
 J=(z-C)^2-64r^3=z^2-2Cz+D .
 \label{eq:curveparams}
\end{equation}
The discriminant of the cubic with roots $x,y,z_0$ gives, for
$V=(x-y)(x-z_0)(y-z_0)$,
\[
 16V^2=16\big[X^2Y^2-4(X^3+Y^3)+18XY-27\big]=J .
\]
Thus $w=4(X-Y)V$ satisfies the elliptic equation $w^2=zJ$ at a regular
value of $s$. This is more than a change of symbols. Cyclically permuting
the roots and simultaneously inverting all three roots generate a group
of order six preserving $(z,w)$. The pair $(s,z)$ recovers two orders of
$X,Y$ and six orders of the roots. Fixing $w$ leaves six possibilities.
This gives the quotient on a generic level of $s$.

For completeness, the level curve itself has genus one. At fixed $x$
its equation is
\[
 x(1+x)y^2+\big((1+x)^2-(s+2)x\big)y+1+x=0 .
\]
The discriminant of this quadratic is a quartic in $x$ with discriminant
$256(s+2)^3(s+3)^2(s-6)$. Thus the smooth completion is a double cover
of a line branched at four points. The degree-six quotient is unramified
by Riemann--Hurwitz. Choosing origins compatibly gives an isogeny.

We recall the trace region and its Haar density
\cite{Evans:2010wra,Bakry_2017}. The variable $s$ ranges from $-3$ to $6$,
since $s+3=|1+x+xy|^2$. The interval for $z$ is
\[
 I_s=[C-8r^{3/2},\ \min(0,C+8r^{3/2})].
\]
Indeed $\bar V=-V$, so $J\le0$. Conversely the cubic
$T^3-XT^2+\bar X T-1$ is invariant in its root set under reciprocal
conjugation. If one root is off the unit circle, the three distinct
roots have the form $h\ee^{\ii\phi},h^{-1}\ee^{\ii\phi},\ee^{-2\ii\phi}$
with $h>0$, $h\ne1$. Multiplying the differences gives a positive
squared Vandermonde. Thus $J<0$ forces unit roots. Boundary values follow
by continuity.

The Weyl formula in the angles of $x$ and $y$ has density
$|V|^2/(6(2\pi)^2)$. The Jacobian follows by differentiating,
\[
 \mathrm dX\wedge\mathrm dY=V\,\mathrm d\log x\wedge\mathrm d\log y,\qquad
 \mathrm ds\wedge\mathrm dz=-w\,\mathrm d\log x\wedge\mathrm d\log y .
\]
The twelve preimages of $(s,z)$ give the probability density
\begin{equation}
  \frac1{32\pi^2}\frac{\sqrt{-J}}{\sqrt{-z}}\dd s\dd z .
 \label{eq:density}
\end{equation}
In this formula one uses the mean over the two orders of $X,Y$
\emph{after} forming the full integrand. Averaging the orientations
of each factor separately would change, for instance, the integral of $XY$.

\subsection{A minimal pair of densities}

Define $h_k(s)$ by integrating $z^k$ against \eqref{eq:density} in $z$
only. Thus $h_0$ is the probability density of $s$ and $h_1/h_0$ gives
the conditional mean of $z$. A polynomial in $X,Y$, averaged over the
two orders, is a polynomial in $s,z$. This reduces all density questions
to the $h_k$.

\begin{theorem}\label{th:density}
The densities of all polynomial insertions form the free
$\CC[s]$-module with basis $h_0,h_1$. On either regular interval
$(-3,-2)$ or $(-2,6)$ the two functions remain independent over
algebraic functions of $s$. They satisfy
\begin{align}
 (2k+7)h_{k+2}-4(k+2)C h_{k+1}+(2k+1)D h_k&=0,\qquad k\ge0,\label{eq:hk}\\
 5 h_1&=(13s^2+60s+36)h_0-4Lh_0',\label{eq:h1}\\
 L&=(s-6)(s+2)(s+3).\nonumber
\end{align}
\end{theorem}

\begin{proof}
On $I_s$ take $w=\sqrt{zJ}\ge0$. The density is proportional to
$(-J)\dd z/w$. Integrating $\mathrm d(z^k J w)$ between the branch
points gives \eqref{eq:hk}, with no boundary term. This is a polynomial
recurrence in $s$.

For the derivative, put $I_k=(32\pi^2)^{-1}\int_{I_s}z^k\dd z/w$.
Integrating $\mathrm d(z^k w)$ gives
\[
 (2k+3)I_{k+2}-4(k+1)C I_{k+1}+(2k+1)D I_k=0 .
\]
We have $h_k=-I_{k+2}+2C I_{k+1}-D I_k$ and
$h_0'=C'I_1-D'I_0/2$. In differentiating, the density vanishes at
each moving endpoint. Its parameter derivative has at worst an
integrable inverse square-root singularity there. The endpoint at zero,
when present, is fixed. Substitution of the two recurrences gives
\eqref{eq:h1}.

To see why two densities are necessary, consider $s\to-2$ from either
side. Here $C\to-8$, $D\to0$, $D'\to-512$. One moving root of $J$
approaches zero linearly and the other tends to $-16$. The integral
$I_1$ stays bounded, $h_0$ tends to a strictly positive finite value,
and $I_0$ diverges logarithmically. For the last assertion let $b$ be
the absolute distance of the approaching root from zero. On writing
$y=-z$ near zero, the singular integral has leading factor $1/4$
times either
$\int_0^\delta [y(y+b)]^{-1/2}\dd y$ or
$\int_b^\delta [y(y-b)]^{-1/2}\dd y$ before the normalisation.
Both equal $\log(1/b)+O(1)$. The smooth factor left after removing
the two near roots differs from $1/4$ by $O(y+b)$, which contributes
a bounded error. The same comparison proves the claims for $I_1,h_0$.
Consequently $h_0'/h_0$ has a nonzero logarithmic leading term.
An algebraic function has a local Puiseux expansion and cannot have
such a term. Equation~\eqref{eq:h1} proves independence.
\end{proof}

The ranks two and three answer different questions. At fixed $s$ the
remaining angular averages need two densities. At fixed coupling the
functions of $t$ already include an integration over $s$. The latter
problem has three independent functions on the symmetric ray.

\subsection{One sequence determines all the moments}\label{sec:ct}

For Laurent polynomials in the torus coordinates $x,y$ put
$M(n,k)=\CT(s^n z^k)$, with $\CT$ taking the constant coefficient.
This is the uniform torus average, before the Weyl factor.
Set $M_n=M(n,0)$. In the following equations a polynomial in $s$
multiplying $M(n,k)$ acts by shifts of $n$. Thus $C M(n,k)$ means
$M(n+2,k)+24M(n+1,k)+36M(n,k)$.

\begin{prop}\label{prop:ct}
All Haar moments of total degree at most $m$ in $X,Y$ are determined
by $M_0,\ldots,M_{m+4}$. The reconstruction uses
\begin{align}
 M(n,1)&=36 M_n+12M_{n+1}-\left(3+\frac4{n+1}\right) M_{n+2},
 \label{eq:firstcolumn}\\
 (2k+3)M(n,k+2)&=4(k+1)C M(n,k+1)-(2k+1)D M(n,k).
 \label{eq:othercolumns}
\end{align}
For any polynomial $P$, put $P^+(X,Y)=(P(X,Y)+P(Y,X))/2$. Then
\begin{equation}
             \int P(X,Y)\dd U=-\frac1{96}\CT\big(JP^+(X,Y)\big).
 \label{eq:ctout}
\end{equation}
\end{prop}
\begin{proof}
In the flat metric on the plane of angles with sum zero, differentiation
gives $\Delta_{\rm tor}s=-2s/3$ and
$|\nabla_{\rm tor}s|^2=6+2s-s^2/2-z/6$. Integrate the divergence of
$s^{n+1}\nabla_{\rm tor}s$ to get \eqref{eq:firstcolumn}.
The higher recurrence follows by using the $I_k$ identity with the
unweighted torus Jacobian. It also follows directly by taking the
constant term of the logarithmic Poisson bracket
$\{s,s^n z^k w\}$. Here
$\{f,g\}=xy(f_xg_y-f_yg_x)$, $\{s,z\}=-w$ and
$\{s,w\}=-(3z^2-4Cz+D)/2$. Every such bracket has zero constant term.
Equation~\eqref{eq:ctout} is the Weyl formula, since $|V|^2=-J/16$.
Assign degrees one to $s$ and two to $z$. The recurrences do not
increase the weighted degree and $J$ adds at most four.
\end{proof}

As a check, the first unweighted terms are $M_0=1$, $M_1=0$ and $M_2=6$.
After the Weyl factor the second moment is two. Substituting the
unweighted answer into a colour contraction would already fail at this
order.
\section{An arithmetic construction of the weights}\label{sec:counts}

There are two ways to get the input to proposition~\ref{prop:ct}.
One uses the number of points on curves over several prime fields.
The other uses the equation of the curves at one prime to higher
precision. We first specify what is read from the geometry.

\subsection{The marked family}

Use a new parameter $\lambda$, distinct from the integration variables.
Consider the elliptic fibration
\begin{equation}
 E_\lambda:\quad y^2=q\big[(q-A)^2-64\lambda\big],\qquad
 A=1+18\lambda-28\lambda^2+10\lambda^3-\lambda^4 .
 \label{eq:k3}
\end{equation}
It has a section at infinity and a rational point of order two at $q=0$.
Its minimal smooth elliptic surface over $\CC$ is a K3 surface.
Indeed the discriminant is $4096\lambda(A^2-64\lambda)^2$, with
\[
 A^2-64\lambda=(\lambda^3-7\lambda^2+11\lambda-1)^2
                  (\lambda^2-6\lambda+1).
\]
The finite singular fibres are multiplicative since the cubic has one
double root and a distinct simple root. At infinity scale $q,y$ by
$\lambda^4,\lambda^6$ respectively and use $1/\lambda$ as local
coordinate. The reduced cubic again has a node. The fibre orders are
$1,4,4,4,2,2$ and $7$ at infinity. The minimal discriminant has degree
24 over the projective line, giving the assertion by the canonical
bundle formula \cite{Schuett:2009pej}.

A period here is an integral of $\mathrm dq/y$ around a closed path on a
smooth fibre. At the node near $q=A$ choose the path encircling the two
nearby branch points and the sign with constant term one. Put
$u_0=\lambda/A^2$. Multiplication by $\sqrt A$ and division by $2\pi\ii$
give the series
\begin{equation}
 H(u_0)=\sum_{j\ge0}H_j u_0^j,\qquad
 H_j=\binom{4j}{2j}\binom{2j}{j}.
 \label{eq:period}
\end{equation}
To check the normalisation, use $v=q/A-1$ on a circle with
$8\sqrt{|u_0|}<|v|<1$. The integral selects the constant term of
$(1+v)^{-1/2}(1-64u_0/v^2)^{-1/2}$. The powers of $v$ must be $2j$
and $-2j$. This also defines the period formally.

The curve at fixed real trace in section~\ref{sec:elliptic} belongs
to this same normalised family. Dividing $z$ by $C$ in $w^2=zJ$ gives
the parameter $r^3/C^2$, with a quadratic twist from the scale factor
$C$. This relation explains our choice of elliptic family. The quartic
$A$ specifies the base on which the point counts will be made.
Other changes of base can give the same normalised period. The trace
data alone do not pick a unique K3 surface.

\subsection{From the period to the triangular lattice}

On the exponent lattice of $x,y$ the six monomials of $s$ give the
steps of a triangular walk. Thus $M_n$ counts the walks of length $n$
that return to the start. A convenient shift is
\begin{equation}
 s+3=(1+x+xy)(1+x^{-1}+(xy)^{-1}),\qquad
 B_n=\CT(s+3)^n=\sum_{k=0}^n\binom nk^2\binom{2k}k.
 \label{eq:walk}
\end{equation}
Matching powers first of $x$ and then of $y$ proves the sum.
The relation between triangular and honeycomb walks is classical
\cite{Guttmann:2010nj}. We need its precise normalisation in
\eqref{eq:period}.

\begin{lemma}\label{lem:walk}
Set $C_0=1+18w-27w^2$. The period and return counts satisfy
\begin{equation}
 \sum_{n\ge0} B_n w^n=C_0^{-1/2}H(w/C_0^2),\qquad
 M_n=\sum_{j=0}^n \binom nj (-3)^{n-j} B_j .
 \label{eq:transform}
\end{equation}
The square root has constant term one.
\end{lemma}
\begin{proof}
The second formula is the binomial theorem.
For the first let $A_{nk}=\binom nk^2\binom{2k}k$ and put
$G_{nk}=k^3(3k-4n)A_{nk}$. Values outside the binomial range are zero.
Direct cancellation gives, for $n\ge2$,
\begin{align*}
 G_{n,k+1}-G_{nk}
  =n^2\big[n^2A_{nk}-(10n(n-1)+3)A_{n-1,k}+9(n-1)^2A_{n-2,k}\big].
\end{align*}
For example, the two ratios needed after clearing denominators are
$n^2A_{n-1,k}=(n-k)^2 A_{nk}$ and
$(k+1)^3 A_{n,k+1}=2(2k+1)(n-k)^2 A_{nk}$. Summing gives a recurrence
with $B_0=1$, $B_1=3$. It says that $F=\sum B_n w^n$ satisfies
\[
 \big[w(1-w)(1-9w)F'\big]'+(9w-3)F=0 .
\]
The ratio of consecutive terms of \eqref{eq:period} gives
$[u_0(1-64u_0)H']'=12H$. Substituting $u_0=w/C_0^2$ and
$F=H(u_0)/\sqrt{C_0}$ gives the same equation. In detail, write
$L=w(1-w)(1-9w)$, $m=C_0'/2$ and $B=C_0^2$. The coefficients of the
chain rule reduce to
\[
 L(B-wB')=C_0w(B-64w),\qquad
 [C_0(Lm)'-3Lm^2-(9w-3)C_0^2]B^2=12(B-wB')C_0^3.
\]
Both are polynomial identities. The recurrence determines the solution
with constant term one.
\end{proof}

All arguments in \eqref{eq:transform} start with $w$ to first order.
Hence only $H_0,\ldots,H_{m+4}$ are needed for a total degree $m$
Haar calculation. This is a use of an elliptic change of variable, in
the general setting of \cite{Maier:2006hdo}. There is no assumption
that two elliptic curves with equal modular invariant have identically
normalised periods.

\subsection{Recovering coefficients from labelled fibres}

Fix an odd prime $p$. Set $h=(p-1)/2$ and $d=\lfloor(p-1)/4\rfloor$.
Use the finite parameters $\lambda$ for which
$\lambda A(A^2-64\lambda)\ne0$ in $\FF_p$. These are the usable fibres.
The point at infinity is included in each count. For the quadratic
character $\chi_p$, the trace formula is
\begin{equation}
 \chi_p(A)\big(p+1-\#E_\lambda(\FF_p)\big)
      =\sum_{j=0}^{d}H_j(\lambda/A^2)^j\pmod p.
 \label{eq:tracepoly}
\end{equation}
To prove it, put $q=A z$ and use Euler's criterion. Power summation
selects $[z^{p-1}]\{z[(z-1)^2-64u_0]\}^h$ because $3h<2(p-1)$.
The coefficient of $u_0^j$ is
$\binom h j(-64)^j(-1)^{h-2j}\binom{p-1-2j}h$.
Reducing $h$ to $-1/2$ and using
$\binom{p-1-2j}h\equiv(-1)^h\binom{h+2j}{2j}$ gives \eqref{eq:tracepoly}.

The polynomial has known constant term one. Thus $d$ distinct nonzero
coordinates $u_0$ suffice. A degree-eight map could, in principle,
supply only about $p/8$ values. That is the obstruction to using this
particular base. It can be resolved by counting pairs of base points.

\begin{theorem}[Availability at every odd prime]\label{th:counts}
For every odd prime the usable labelled fibres of \eqref{eq:k3} determine
the polynomial in \eqref{eq:tracepoly} among polynomials of degree at most
$d$ with constant coefficient one. For $p\ge103$ the number of distinct
usable coordinates is at least
\begin{equation}
             \frac{(p-17)^2}{2p-16+6\sqrt p}>\frac p4 .
 \label{eq:valuebound}
\end{equation}
\end{theorem}

\begin{proof}
Suppose first $p\ge103$. The branch data of $\lambda\mapsto\lambda/A^2$
are in table~\ref{tab:ram}. For a verification, put
$C_1=\lambda^3-7\lambda^2+11\lambda-1$ and
$C_2=\lambda^2-6\lambda+1$. We have
$A-2\lambda A'=(7\lambda-1)C_1$ and
\[
 \operatorname{disc}\big(A C_1 C_2(7\lambda-1)\big)
                 =2^{71}3^6\,37^3\,101^3.
\]
The fourth branch value is the image of $1/7$. It differs from $1/64$
since $64(823543)-52881984=-2^7\,37^2$. These checks ensure that the
listed points do not merge and the cover is tame.

\begin{table}[tb]
\centering
\caption{Ramification for the map of degree eight. The last column
counts the loss of cycles on the 56 ordered pairs of distinct sheets.}
\label{tab:ram}
\begin{tabular}{lcc}
\toprule
Branch value & Cycle lengths & Loss on pairs\\
\midrule
$0$ & $7,1$ & 48\\
$\infty$ & $2,2,2,2$ & 28\\
$1/64$ & $2,2,2,1,1$ & 27\\
$823543/52881984$ & $2,1,1,1,1,1,1$ & 13\\
\bottomrule
\end{tabular}
\end{table}

The geometric monodromy is transitive. The seven-cycle fixes a letter and
acts transitively on the other seven. Thus the group is doubly transitive.
In particular the cover of ordered distinct pairs over the regular
values is geometrically connected. Its smooth projective completion has
degree 56 over the coordinate line. For cycle lengths $m_i$ on the eight
sheets, the number of cycles on distinct pairs is
$\sum_{i,j}\gcd(m_i,m_j)-\#\{i\}$. This follows by advancing around two
cycles together and removing the diagonal. Riemann--Hurwitz gives
\[
                 2g-2=-112+48+28+27+13=4 .
\]
The genus is three. The Hasse--Weil bound
\cite{Stichtenoth_2009} gives at most $p+1+6\sqrt p$ rational points
on the completion.

Removing the branch fibres discards at most $2+4+5+7=18$ points
of the source projective line. Write $N\ge p-17$ for the remaining
number of rational points and $m_u$ for their multiplicities above $u$.
Every distinct rational pair above a regular value gives a rational
point on the completion. Therefore $\sum m_u(m_u-1)\le p+1+6\sqrt p$.
Cauchy--Schwarz gives at least $N^2/(N+p+1+6\sqrt p)$ distinct
coordinates, implying \eqref{eq:valuebound}. The last comparison follows
from $p-17\ge0.83p$ and $6\sqrt p\le0.6p$ for $p\ge103$.

For the remaining primes the following finite enumeration gives the
number of nonzero usable coordinates. To reproduce it, start an empty
set for each prime, loop over $\lambda=1,\ldots,p-1$, skip the values
with $A(A^2-64\lambda)=0$, and insert $\lambda A^{-2}$ in the set.
\[
\begin{array}{c|rrrrrrrrrrrrr}
p&3&5&7&11&13&17&19&23&29&31&37&41&43\\ \hline
\#&1&1&1&7&7&10&11&11&17&18&20&23&27\\[2pt]
p&47&53&59&61&67&71&73&79&83&89&97&101\\ \hline
\#&27&32&33&36&39&43&43&51&52&54&63&66
\end{array}
\]
Every count is at least $d$. For five and seven the known constant term
is essential for this interpolation from a single nonzero value.
\end{proof}

For a desired order $N$ take primes $p>4N$ whose product exceeds $64^N$.
The theorem gives the residues of every $H_j$ for $j\le N$.
Since $0<H_j\le64^j$, the Chinese remainder theorem recovers the
integers. All subsequent divisions can take place over $\QQ$.
The labels on the fibres specify both the twist and the evaluation point.
An aggregate count on the whole surface would lose that information.

\subsection{A sharp stopping rule at one prime}\label{sec:lift}

A lift of the same Laurent expression gives a second algorithm.
It uses the equation over the integers and works even at three.
Congruences for Laurent powers and hypergeometric periods have a broader
theory \cite{VZ21}. Here we ask for the first coefficient at which a
particular finite lift fails.

Let $p$ be odd, $r\ge0$, $s\ge1$ integers, $q=p^r$ and $R=r+s$.
Here $s$ is a precision index. Put $B(k)=(-4)^k\binom{(p^R-1)/2}{k}$
and $C_k=\binom{2k}{k}$. The constant term in $v$ of
$[(1+v)(1-64u_0/v^2)]^{(p^R-1)/2}$ has coefficients
$H_R(j)=B(j)B(2j)$.

\begin{theorem}\label{th:lift}
Modulo $p^{s+1}$, the first difference between $H_R(j)$ and $H_j$
is at $j=q$ for $p\ne7$, and at $j=2q$ for $p=7$. The respective
differences at that index are $-28p^s$ and $3p^s$ modulo $p^{s+1}$.
\end{theorem}
\begin{proof}
Set $P=p^s$ and work modulo $p^{s+1}$ and $T^{pq}$. In this ring
$P^2=0$. Since $\binom{p^R-1}{k-1}\equiv(-1)^{k-1}\bmod p$ for
$1\le k\le p^R$, the identity
$k\binom{p^R}{k}=p^R\binom{p^R-1}{k-1}$ shows that only exponents
$k=mq$ can contribute to $(1-4T)^{p^R}-1$ in this range. Their
coefficients are $-P4^m/m$ modulo $p^{s+1}$. Squaring both sides
and cancelling the unit with constant term two proves
\begin{equation}
 \sum B(k)T^k=
 \left(\sum C_k T^k\right)
 \left(1-P\sum_{m=1}^{p-1}\frac{4^m}{2m}T^{mq}\right).
 \label{eq:lift}
\end{equation}
Indeed, multiplying either square by $1-4T$ gives $(1-4T)^{p^R}$.

For $j<q$ the first factor of the diagonal $B(j)B(2j)$ is unchanged.
If $2j\ge q$, doubling $j$ has a carry and $p$ divides $C_j$,
which cancels the possible error in the second factor.
At $j=q$ the changes in the two factors, divided by $P$ and read
modulo $p$, are $-2$ and $-2C_q-4$. The original factors have residues
$2,6$ by the binomial digit rule. The product changes by $-28P$.

For $p=7$, write $j=q+b$ with $0\le b<q$. The rule
$C_{mq+b}\equiv C_m C_b\bmod p$ follows by splitting the base-$p$
digits if $2b<q$. Otherwise both sides vanish by a carry. In the first
case the preceding changes at $q$ and $2q$ acquire factors $C_b$ and
$C_{2b}$, so the error is $-28P C_b C_{2b}$. In the second case the
change in the first factor vanishes and its original residue is zero.
Thus the whole next block agrees. At $j=2q$ the first four correction
coefficients in \eqref{eq:lift} are $-2,-4,1,3$ modulo seven.
The two changes divided by $P$ are $-8$ and
$-2C_{3q}-4C_{2q}+C_q+3\equiv-59$. The resulting error divided by $P$
is $-8\cdot70-59\cdot6\equiv3\bmod7$.
\end{proof}

To recover through degree $N$, choose $p^{s+1}>64^N$ and the least
$r$ for which the first difference is beyond $N$. Reading the least
nonnegative residues gives the exact integers. The gain at seven
concerns this lift. It assigns no distinguished physical role to a prime.
\section{Putting the weights on a lattice}\label{sec:surfaces}

\subsection{Face labels}

A face of a lattice is the elementary square bounded by four links.
Expanding its weight in characters assigns a representation $\lambda$
to that square. With $\chi_\lambda$ the character and $d_\lambda$ its
dimension, the coefficient is
\begin{equation}
 b_\lambda(t,\theta)=\int\overline{\chi_\lambda(U)}
                            \ee^{tS}\dd U .
 \label{eq:face}
\end{equation}
Here $\lambda$ labels a representation and is unrelated to the
base parameter in \eqref{eq:k3}. Theorem~\ref{th:rank} applies to every
such coefficient. It also applies
if a prescribed trace polynomial is inserted on the face. The local
dimension of this list of functions is exact because characters span
the polynomial class functions.

For clarity about convergence, expand the exponential in the two
fundamental traces before decomposing their products. At orders $i,j$
the sum of multiplicities times dimensions is $3^{i+j}$, the dimension
of the tensor product. Thus
\[
           \sum_\lambda d_\lambda |b_\lambda(t,\theta)|
                  \le \exp(6|t|).
\]
Since $|\chi_\lambda|\le d_\lambda$, any finite lattice permits the
character sums to be integrated term by term. This statement takes
the absolute value after the contractions for a specified face label.

To see where the arithmetic input enters at a general angle,
take one monomial of the character polynomial. Its contribution
to a Taylor coefficient is
\begin{equation}
 [t^n]\int X^iY^j\ee^{tS}\dd U
 = \frac{1}{n!}\sum_{k=0}^n\binom nk u^{2k-n}
                     \int X^{i+k}Y^{j+n-k}\dd U .
 \label{eq:tilt}
\end{equation}
Thus the moment table of section~\ref{sec:ct} supplies every
angular direction at once. For a character polynomial of total
degree $m$, the period through degree $m+n+4$ suffices for the
coefficient of order $n$. We next give a second, shorter bound.

\subsection{One link shared by many squares}

To join several squares we need the integral of a product of entries
on their common link. The following standard invariant-tensor argument
also shows where the period enters this second part of the calculation.

First convert each conjugate entry to its signed two-by-two cofactor.
For a list of forward entries the centre forces the integral to vanish
unless the length is $3j$. Partition those $3j$ labelled positions into
unordered triples. In each triple put the alternating tensor $\epsilon$
on the row indices and on the column indices in the same order.
Multiply and sum over the partitions to form a matrix $A_j$ on the
tensor power. The order within each triple has no effect on the product.

The Haar integral $P_j$ of $U^{\otimes 3j}$ is the orthogonal projection
onto the invariant tensors. Both ends of $A_j$ lie in this subspace.
The permutations of the slots commute with $A_j$ and act irreducibly
on the invariant subspace by Schur--Weyl duality, with diagram
$(j,j,j)$ \cite{Fulton:2004uyc}. Each partition contributes $6^j$ to the
trace of $A_j$, and there are $(3j)!/(6^j j!)$ partitions. Hence
\begin{equation}
       P_j=\frac{j!\,D_j}{(3j)!}A_j,\qquad
       D_j=\Tr P_j=\int X^{3j}\dd U .
 \label{eq:seam}
\end{equation}
This reproduces the usual scalar $2/[(j+1)!(j+2)!]$ by the hook-length
formula. Alternatively proposition~\ref{prop:ct} supplies $D_j$ from
$H_0,\dots,H_{3j+4}$. It works with the same period that supplied the
face coefficients. The signs in $A_j$ are separate combinatorial data.

A physical check on the scalar is to split the link in two and sum over
all colours at the new vertex. The new operator is $P_j^2=P_j$.
Since $A_j$ is a nonzero multiple of this projection, there is exactly
one nonzero multiple of $A_j$ with this property. This check is made
on the whole shared link. Integrating each visit independently spoils
it as a rule for joint measurements.

For example, consider two parallel forward visits and two return visits.
For distinct colours at each end the integrals of
$|U_{11}|^2|U_{22}|^2$ and $U_{11}U_{22}\overline{U_{12}U_{21}}$
are respectively $1/8$ and $-1/24$. To see this, condition the second
row on the first row $r$. Its covariance is half the projection
orthogonal to $r$. A uniform complex unit row has
$\mathbb E |r_1|^2=1/3$ and $\mathbb E |r_1r_2|^2=1/12$
by the uniform simplex law of the squared moduli. Substitution gives
the stated numbers. Using two independent link matrices would give
$1/9$ and zero. The change of sign in the exchange measurement is an
important part of the surface weight.

\subsection{How far must we read the period?}\label{sec:short}

There is a shorter route for links with many visits. A junction with $j$
triples needs the period only through degree $j$, although $D_j$ is a
moment of degree $3j$. This saves a factor close to three in the depth
of the point-count algorithm.

\begin{prop}[A direct formula and its converse]\label{prop:seam}
Let
\[
 R=1+12v,\qquad D=1+36v+216v^2,\qquad
 q=\frac{v(1+8v)^2}{R^3},\qquad u_0=\frac{v(1+9v)^3}{D^2}.
\]
Given a formal series $F$, define $\Phi_F$ by
$\Phi_F(q)=R D^{-1/2}F(u_0)$. For the period $H$ one has
\begin{equation}
  D_j=\frac{2[q^j]\Phi_H}{(j+1)^2(j+2)} .
  \label{eq:shorter}
\end{equation}
Replace $H$ by $F$ on the right and use these numbers in
\eqref{eq:seam}. The resulting matrices are nonzero and unchanged by
subdivision through $j=J$ if and only if $F$ and $H$ agree through degree $J$.
\end{prop}

\begin{proof}
Let $\Phi(q)=\sum_{j\ge0}(3j)!q^j/(j!)^3$. Its coefficient ratio gives
$[q(1-27q)\Phi']'=6\Phi$. On substitution, both $Y=\Phi(q)/R$ and
$Y=H(u_0)/\sqrt D$ solve
\[
        [v(1+8v)(1+9v)Y']'+6 RY=0 .
\]
For an explicit chain-rule check set $L=v(1+8v)(1+9v)$.
For $(g,E,K,k)=(q,R,27,6)$ or $(u_0,\sqrt D,64,12)$, the identities
are $Lg'=E^2 g(1-Kg)$ and
$(L E'/E)'-L(E'/E)^2-k E^2 g'=6R$. They follow by clearing
denominators. The equation determines all coefficients after the constant
term, which is one in either case. Thus $\Phi_H=\Phi$.
The hook-length formula now gives \eqref{eq:shorter}.

Both substitutions start with $v$ and the prefactor has constant term
one. The transform and its inverse preserve the degree and value of a
first difference. By \eqref{eq:seam}, for each $j$ the nonzero projection
condition fixes the scalar multiplying $A_j$ uniquely. This proves the
equivalence, including the empty link.
\end{proof}

The converse fixes a series once the change of variables, the scalar
conversion and the alternating tensors have been specified. It places
no condition on a different choice of those inputs.

For a monomial $X^iY^j$ we may assume $i\ge j$ by inversion. Replace
the $j$ reverse visits by cofactors. If $i+2j$ is divisible by three
then the projection needs $(i+2j)/3\le (i+j)/2$ triples. Otherwise the
answer is zero. It follows that for \emph{all} trace monomials of total
degree at most $m$, the first $\lfloor m/2\rfloor+1$ coefficients of
$H$, starting with its constant term, are enough. In \eqref{eq:tilt}
this reduces the required degree to $\lfloor(m+n)/2\rfloor$. This second route
trades the low-order moment recurrence for a larger sum over routings.

\begin{figure}[tb]
\centering
\includegraphics[width=.94\linewidth]{junction.pdf}
\caption{A link visited by three forward strands. Each end contributes
an alternating tensor. Subdivision introduces an ordered intermediate
colour word. For three visits exactly six words survive and the
normalisation is $1/6$. For six visits the different partitions into
triples overlap, so the scalar in \eqref{eq:seam} is $1/72$. The square of $1/6$ would overcount it.}
\label{fig:join}
\end{figure}

\subsection{An explicit surface sum}

For a finite set of plaquettes take the product of their exponential
weights, with arbitrary orientations and couplings. A Taylor term
specifies $r_p$ copies of the forward square and $s_p$ copies of the
reverse square at plaquette $p$. Their factor is
$(t_pu_p)^{r_p}(t_p/u_p)^{s_p}/(r_p!s_p!)$. Trace the colour at
each corner, collect all visits to each underlying link, replace the
reverse visits by cofactors and use \eqref{eq:seam} once on that link.
Figure~\ref{fig:join} illustrates the local operation. Fixed polynomial
boundary insertions simply add visits and coefficients.

This is an absolutely convergent signed sum even if the choices of
triples are left separate. With the row letters fixed, a surviving
partition at a link with $3j$ forward visits must match the second
and third groups of $j$ letters to the first group. At most $(j!)^2$
partitions do so. Their total absolute contribution is bounded by
$2/[(j+1)^2(j+2)]\le1$. Each reverse visit adds at most a factor two,
and each square at most $3^4$ corner assignments. These exponential
costs are summable against the face factorials. Haar projection proves
the equality with the link integral term by term. This argument gives
a surface sum with labelled junctions. No positive probability on
individual routings is required.

\section{A rational time step for electric propagation}\label{sec:strip}

The same character weights determine the propagation of colour across
a temporal plaquette. We now ask how closely a rational rule on bundles
of strands can reproduce this propagation. We first compare the electric
steps in isolation and then insert the same interactions in both
evolutions. For background on heat kernels and time
transfer in lattice gauge theory see
\cite{Menotti:1981ry,Kanwar:2021tkd}.

\subsection{Fixing the clock by a single strand}

Use $s=X+Y$ as before. On one link let $W_\beta$ denote convolution
by the probability measure
\[
  \dd\mu_\beta(g)=\frac{\ee^{-\beta\sigma(g)}\dd g}
                         {\int\ee^{-\beta\sigma}\dd g},\qquad
  \sigma=1-s/6 .
\]
The multiplier on an irreducible representation $\lambda$ is
$r_\lambda=b_\lambda(\beta/6,0)/(d_\lambda Z(\beta/6))$.
Here and below the two subscripts on $r$ or $k$ are Dynkin labels.
With $t=\beta/6$, the fundamental and adjoint multipliers can thus be
computed from the three functions in theorem~\ref{th:rank}, using
\eqref{eq:adjoint} for the latter. The loss on the fundamental
representation defines the time step
\begin{equation}
 \delta=1-r_{10}=\mathbb E_{\mu_\beta}\sigma
      =1-\frac{Z'(\beta/6)}{6Z(\beta/6)} .
 \label{eq:clock}
\end{equation}
The derivative with respect to $\beta$ is $-\operatorname{Var}_{\mu_\beta}\sigma<0$.
The clock decreases from one to zero, so every small prescribed step
determines a unique $\beta$. The point of this convention is to
compare two evolution rules after they agree on a single strand.

For a fixed move probability $0<p\le1$, use the identity with
probability $1-p$. Otherwise take a uniform conjugate of
$\operatorname{diag}(1,\ee^{2\ii x},\ee^{-2\ii x})$ where
$\sin^2 x=3\delta/(4p)$ and $x$ is small and positive. Write
$K_{\delta,p}$ for the corresponding convolution. Its multiplier is
\begin{equation}
 k_{ab}=1-p+p\,\frac{\chi_{ab}(z,z)}{d_{ab}},\qquad
 z=3(1-\delta/p),\qquad d_{ab}=(a+1)(b+1)(a+b+2)/2 .
 \label{eq:strip}
\end{equation}
Here $(a,b)$ are Dynkin labels and $\chi_{ab}$ is written in $X,Y$.
Characters have integer coefficients in these variables, so rational
$p,\delta$ give a rational step on every bundle. No group coordinate
is needed to evaluate \eqref{eq:strip}. For example, take $p=1/2$
and $\delta=2/[3(N^8+1)]$. Then $z=3-4/(N^8+1)$.
Averaging with the identity in this way guarantees nonnegative
multipliers. There is a better choice.

\begin{theorem}[Sharp electric comparison]\label{th:strip}
Fix $T>0$, set $m=\lfloor T/\delta\rfloor$ and let $\beta$ be given by
\eqref{eq:clock}. For $p=4/5$ the multipliers are nonnegative for small
$\delta$, and
\begin{equation}
 \sup_{1\le n<\infty}
 \big\|(K_{\delta,p}^{\otimes n})^m-(W_\beta^{\otimes n})^m\big\|
                \asymp_T\delta^2 .
 \label{eq:power}
\end{equation}
The norm acts on Haar $L^2(\SU(3)^n)$. For every other fixed
$p\in(0,1]$ the order is $\delta$. No central probability supported
on elements with real trace, even if it depends on $\delta$, can give
$o(\delta^2)$ in \eqref{eq:power} while matching the fundamental loss.
\end{theorem}

The notation $\asymp_T$ means upper and lower bounds by positive
constants depending on $T$ times the indicated power, as $\delta\downarrow0$.
The estimate is uniform in the number of links, with no bound on
the strand labels. Restricting to the gauge-invariant subspace retains
the upper bound. The comparison is with the discrete Wilson electric
step at the same clock reading. Convergence to a continuous-time Hamiltonian
is a separate estimate.

\subsection{Matching two radial moments}

Put $\Lambda_{ab}=(a^2+ab+b^2+3a+3b)/4$. With the trivial label
excluded, the real normalised characters have the uniform expansion
\begin{equation}
  1-\Ree\chi_{ab}(g)/d_{ab}
   =\Lambda_{ab}\sigma(g)+B_{ab}\sigma(g)^2
                  +O\big(\Lambda_{ab}^3\sigma(g)^3\big),
  \qquad |B_{ab}|\le C\Lambda_{ab}^2 .
 \label{eq:radial}
\end{equation}
To verify it, write $g=\exp(\ii H)$ near the identity with $H$
traceless Hermitian. On a diagonal $H$ the real normalized
character is an average of cosines. Each frequency applied to $H$
has modulus at most $(a+b)\|H\|$ since the representation occurs in
a tensor product of $a+b$ factors. The Taylor remainder through
degree four is therefore bounded by $C(a+b)^6\|H\|^6$.
Symmetric polynomials in three eigenvalues of sum zero have, in degrees
two and four, only the invariants $\Tr H^2$ and $(\Tr H^2)^2$
up to scale. Here $\Tr H^2=\|H\|^2$. Since
$\sigma=\|H\|^2/6-\|H\|^4/144+O(\|H\|^6)$, one can use
$\sigma,\sigma^2$ instead.

For the linear coefficient use the Weyl formula on the class in
\eqref{eq:strip}. With $A=a+1,B=b+1$ and
$\operatorname{sinc}(v)=\sin(v)/v$, it gives
\begin{equation}
 \frac{\chi_{ab}(z,z)}{d_{ab}}=
 \frac{\operatorname{sinc}(Ax)\operatorname{sinc}(Bx)
             \operatorname{sinc}((A+B)x)}
      {\operatorname{sinc}(x)^2\operatorname{sinc}(2x)} .
 \label{eq:sine}
\end{equation}
Expand to order two and use $\sigma=4\sin^2 x/3$ to obtain
$\Lambda_{ab}$. Off a fixed neighbourhood of the identity, $\sigma$
is bounded below, so \eqref{eq:radial} holds there by increasing the
constant. The trivial multiplier is exactly one in both rules.

The Wilson law satisfies
\begin{equation}
 \delta=4/\beta+O(\beta^{-2}),\qquad
 \mathbb E_{\mu_\beta}\sigma^2=\tfrac54\delta^2+O(\delta^4),
 \qquad \mathbb E_{\mu_\beta}\sigma^3=O(\delta^3).
 \label{eq:clockmom}
\end{equation}
For a proof use smooth coordinates at the unique nondegenerate
minimum in which $\sigma$ is a squared radius. The spherical mean
of the volume density in eight dimensions is $c_0+c_1\sigma+O(\sigma^2)$,
$c_0>0$. Thus the first three unnormalised integrals, for powers
$j=0,1,2$, are a common constant times
$\Gamma(4+j)\beta^{-4-j}[1+(4+j)c_1/(c_0\beta)+O(\beta^{-2})]$.
Division proves the first two claims, including cancellation of the
cubic error in the second. The third follows in the same coordinates.

For the two-point rule the second and third moments are
$\delta^2/p,\delta^3/p^2$. The value $4/5$ is therefore the ordinary
radial moment match in dimension eight, as in Gaussian cubature
\cite{Orive_2020}. Its use here is that the entire fourth-order
invariant is radial. Equation~\eqref{eq:radial} gives
\begin{equation}
 |k_{ab}-r_{ab}|\le C(\delta\Lambda_{ab})^3
        \quad(p=4/5).
 \label{eq:onestep}
\end{equation}
For any other fixed $p$ the power is two when $\delta\Lambda_{ab}\le1$.

\subsection{Controlling all the labels at once}

A Taylor estimate at fixed label does not control the norm in
\eqref{eq:power}. We need both multipliers to obey
\begin{equation}
 \max(|k_{ab}|,|r_{ab}|)\le
             \exp[-c_p\min(\delta\Lambda_{ab},1)] .
 \label{eq:gap}
\end{equation}
When $\delta\Lambda_{ab}$ is sufficiently small this follows from
\eqref{eq:radial} and \eqref{eq:clockmom}. Otherwise $(A+B)x$ in
\eqref{eq:sine} is bounded away from zero. The absolute value of
that sinc factor is bounded away from one and the denominator tends
to one, proving the bound for $k$. Moreover a negative product in
\eqref{eq:sine} has a factor with argument $v\ge\pi$. There
$|\operatorname{sinc}v|\le \max(1-10\pi/41,10/41)<1/4$, by splitting
at $41/10$ and using $|\sin v|\le v-\pi$ on the first piece.
This gives nonnegativity of \eqref{eq:strip} at $p=4/5$ for small
$\delta$.

For the Wilson multiplier, $r_{ab}\ge0$ by the tensor expansion.
The positive group Laplacian has eigenvalue $8\Lambda_{ab}/3$,
as follows also by taking the Laplacian of \eqref{eq:radial} at the
identity. Integration by parts gives $r_{ab}\le C\beta/\Lambda_{ab}$,
since $|\nabla\sigma|^2\le C\sigma$, $\Delta\sigma$ is bounded and
$\mathbb E_{\mu_\beta}\sigma=O(\beta^{-1})$. This handles
$\Lambda_{ab}\ge C_1\beta$ for sufficiently large $C_1$.
For the remaining labels integrate \eqref{eq:radial} only over
$\eta/\beta<\sigma<2\eta/\beta$. For small fixed $\eta$ the linear
term dominates the two errors uniformly when $\Lambda_{ab}\le C_1\beta$.
The annulus has Wilson probability bounded below by the same radial
calculation as in \eqref{eq:clockmom}. This proves \eqref{eq:gap}.

Here is a useful estimate for an arbitrary number of links. Put
$y_i=\min(\delta\Lambda_i,1)$ at link $i$ and $y=\sum_i y_i$.
Take $q=2$ for the matched rule and $q=1$ otherwise.
Enlarging the constant to cover $y_i=1$ gives
$|k_i-r_i|\le A y_i^{q+1}$ everywhere. On a tensor block let $K,R$
denote the products of the respective multipliers. Then
$\max(|K|,|R|)\le\exp(-c_p y)$. A telescoping sum gives
$|K-R|\le A\sum_i y_i^{q+1}\le A y^{q+1}$.
Telescoping the powers gives, for $m\ge2$,
\begin{equation}
   |K^m-R^m|\le A m y^{q+1}\exp[-c_p(m-1)y]
        \le \frac{A}{m^q}\left(\frac{2(q+1)}{c_p}\right)^{q+1}.
 \label{eq:tensorbound}
\end{equation}
For the last inequality use $m-1\ge m/2$ and $z\le\ee^z$
at $z=c_p m y/[2(q+1)]$. The Peter--Weyl decomposition takes
the operator norm by supremum over these blocks. The bound is
independent of their number and proves both upper estimates.

\subsection{What a real trace cannot measure}

The adjoint multiplier of any central law with fundamental loss
$\delta$ is
\[
   1-\tfrac94\delta+\tfrac98\mathbb E\sigma^2+
                       \tfrac18\mathbb E(\Imm X)^2 .
\]
Under the Wilson law $\mathbb E(\Imm X)^2$ is of order $\delta^3$
since $\Imm X=-\Tr H^3/6+O(\|H\|^5)$. Thus for $p\ne4/5$ the
one-step adjoint difference has nonzero quadratic term
$\tfrac98(1/p-5/4)\delta^2$ for the strip minus Wilson. Taking the
$m$th power multiplies this difference by a factor asymptotic to
$T\exp(-9T/4)/\delta$.

The lower bound for \emph{every} real-trace rule follows from
\[
   \mathbb E(X-Y)^2
        =12r_{20}+6r_{10}-16r_{11}-2 ,
\]
where the $r$'s now refer to the law being tested. This uses
$\chi_{20}=X^2-Y$, $\chi_{11}=XY-1$ and inversion symmetry, which
holds for central real-trace laws. The left side vanishes for those
laws. For Wilson it is $-4\mathbb E(\Imm X)^2$. As the fundamental
term is fixed, at least one of the $(2,0),(1,1)$ multipliers differs
by at least $c\delta^3$. For either fixed label both multipliers
are in $[1-C\delta,1]$ by \eqref{eq:radial} and boundedness of
$\sigma$. The power difference is therefore at least $c_T\delta^2$.
This completes the proof of theorem~\ref{th:strip}.

One can check the first inaccessible term explicitly. Under Wilson,
$\sqrt\beta H$ tends locally after rescaling to a Gaussian of
covariance $3I$ in the trace metric, with convergence of all moments
by quadratic domination. For $P(H)=\Tr H^3$, $\Delta P=0$ since
there is no nonzero invariant linear polynomial, and
$|\nabla P|^2=3\|H\|^4/2$ by projection to the traceless subspace.
Gaussian integration by parts gives $\mathbb E P^2=\mathbb E|\nabla P|^2
=1080$ for this Gaussian. Hence
$\mathbb E_{\mu_\beta}(\Imm X)^2\sim15\delta^3/32$.
When $p=4/5$ the Wilson multiplier minus the strip multiplier,
divided by $\delta^3$, tends to $15/256$ for the adjoint and
$-5/64$ for $(2,0)$.
\subsection{Inserting interactions between steps}\label{sec:walks}

An interaction can change the label at every time slice, so the scalar
telescoping argument alone no longer applies. There is a useful extension
when a single insertion changes the labels by a controlled amount.

On a product of links, with an optional auxiliary Hilbert space, group
the representation blocks by their integer height
\[
  h=\left\lfloor\left(\sum_e(a_e+b_e)^2\right)^{1/2}\right\rfloor .
\]
An operator has width $j$ if it connects only heights at distance at
most $j$. Multiplication by one oriented matrix entry has width one,
by the tensor product with the fundamental or dual representation.
Write $V_\delta=\sum_{j\ge0}V_{\delta,j}$ with $V_{\delta,j}$ of
width at most $j$ and suppose
\begin{equation}
 \sup_\delta\sum_{j\ge0}(1+j)^7\|V_{\delta,j}\|\le M<\infty .
 \label{eq:band}
\end{equation}
For an electric step $U$ on all the links set
$F(U)=D_\delta U D_\delta$, $D_\delta=I+\delta V_\delta/2$.

\begin{theorem}\label{th:bands}
Under \eqref{eq:band}, with the same insertion on both sides of the
comparison and $m=\lfloor T/\delta\rfloor$,
\[
 \big\|F(K_{\delta,4/5}^{\otimes n})^m-F(W_\beta^{\otimes n})^m\big\|
                    \le C_{T,M}\delta^2 .
\]
No commutation with the electric steps is assumed. The constant is
independent of the number of links if $M$ is.
\end{theorem}

\begin{proof}
Expand the $2m$ insertion factors. Fix $k$ occupied positions and
their widths $j_1,\ldots,j_k$ with sum $b$. For now omit the scalar
$(\delta/2)^k$ and bound each insertion by its norm. On an input
of height $h$ all intervening heights lie in the band $|h'-h|\le b$.
On a block of height $h'$ we have
$3(h')^2/16\le\sum_e\Lambda_e\le(h'+1)^2$.
The product estimates preceding \eqref{eq:tensorbound} give a
one-step difference at most
$C\min(1,\delta^3(h+b+1)^6)$ on the band. Each remaining electric
step has norm at most
$\exp[-c\min(1,\delta(h-b)_+^2)]$ there.

Telescope the $m$ electric steps. For $h\le 2b+1$ the cost is at most
$C_T\delta^2(1+b)^6$ times the product of insertion norms.
For $h>2b+1$ and $\delta h^2\le1$, use the boundedness of
$h^6\exp(-c'Th^2)$ to get $C_T\delta^2$. For $\delta h^2>1$
in this last height range the bound is $2m\exp[-c'(m-1)]$.
These estimates hold on each input height space. At any output height
at most $2b+1$ such images overlap. Cauchy--Schwarz therefore costs
at most $\sqrt{2b+1}$ in operator norm. Use
$(1+b)^7\le\prod_l(1+j_l)^7$ and restore the scalar factors. The
whole sum is bounded by
$C_T\delta^2(1+\delta M/2)^{2m}\le C_T\delta^2\exp(TM)$.
\end{proof}

\subsection{Open paths and elementary squares}\label{sec:paths}

Consider a fixed finite simple bipartite graph. The electric,
magnetic and hopping terms have the form familiar from Hamiltonian
lattice gauge theory \cite{Kogut:1974ag}. Closed paths of length
four also generate plaquette terms in other constructions, including
the auxiliary-particle mechanism in \cite{Zohar:2013zla}.
Here we specify the path weights and compare two electric steps
in the presence of the same paths. Give each edge a sign $\eta_e=\pm1$ in both
directions. Put one fermionic colour triplet at each vertex.
For an oriented path $P$ from $x$ to $y$, let $U_P$ be the ordered
transport back to $x$ and $B(P)=\psi_x^\dagger U_P\psi_y$.
For a closed path let $W(P)=\Tr U_P$. Write $\eta(P)$ for the
product of the signs. The expressions can equivalently be evaluated
by adding the indicated sides and endpoint tensors to the worldsheet.

Set $\delta_N=2/[3(N^8+1)]$, $y_N=\alpha/N^2$ and $b_N=\nu/N^3$,
with fixed positive $\alpha,\nu$. Use the bounded self-adjoint insertion
\begin{equation}
  V_{\delta_N}=\frac1{\delta_N}\sum_{j=1}^N y_N^j
  \left[b_N^2\sum_{|P|=j}\eta(P)B(P)
  -\frac1j\sum_{\substack{|P|=j\\P\ {\rm closed}}}^{\prime}
                   \eta(P)W(P)\right].
  \label{eq:walkgas}
\end{equation}
The first sum counts walks with two distinguished ends. The second
counts rooted closed walks, omitting walks that reduce cyclically to
the empty path by immediate reversals. The minus sign and the factor
$1/j$ are choices of the path law. The two orientations give adjoints.

A walk of length $j$ has width at most $j$ and norm bounded by a
constant independent of $j$, by unitarity and the fermion norm bound.
The number of such walks is at most the vertex count times the maximum
degree to the power $j$. A nontrivial closed walk has length at least
four. Thus the series of bounds with the additional factor $(1+j)^7$
is uniformly bounded for all sufficiently large $N$, by summing
geometric tails starting at one and four respectively. This proves
\eqref{eq:band} and gives the second-order comparison for the same
growing list of allowed paths in both transfers.

As $N\to\infty$ the insertion converges in norm to
\begin{equation}
 V=\frac32\alpha\nu^2\sum_e\eta_e(B_e+B_e^\dagger)
      -\frac32\alpha^4\sum_f\eta(\partial f)(W_f+W_f^\dagger),
 \label{eq:limitingV}
\end{equation}
where $e$ and the simple squares $f$ have one selected orientation
each. The four possible starting points of each directed square cancel
the divisor four. All longer open paths cost $O(N^{-2})$ after time
scaling and all longer closed paths cost $O(N^{-4})$.
The magnetic and hopping strengths remain adjustable through two
independent activities.

For clarity, let $H_0$ act by $\sum_e\Lambda_e$ on each block.
Either interacting step raised to $m$ converges in norm at fixed
positive $T$ to $\exp[-T(H_0-V)]$. Indeed the same band proof
compares either step with $F(\exp(-\delta H_0))$ at cost $O_{T,M}(\delta)$,
using the quadratic scalar error against the exponential.
Replacing $V_\delta$ by $V$ costs $O_T(\|V_\delta-V\|)$ by telescoping.
At each fixed order in $V$, expanding the remaining product gives
the time-ordered Riemann sum for the bounded-perturbation series.
Two half insertions at an interior time give total first-order weight
$\delta$, and repeated times and endpoints have vanishing total weight
at fixed order. Off the coincidence and endpoint faces of the time
simplex, the heat factors are norm continuous. A neighbourhood of
those faces has arbitrarily small total weight by boundedness.
The order-$k$ terms are dominated by $(T\|V\|)^k/k!$, proving norm
convergence. The second-order statement compares the two electric
rules with identical insertions. In \eqref{eq:walkgas} the slower
convergence of the insertions themselves also contributes to the
Hamiltonian limit.

\section{Numerical examples and methods of verification}\label{sec:checks}

As a reproducible example take $t=1/2$ and $\theta=0$. Table~\ref{tab:values}
gives three unnormalised coefficients. In ordinary decimal notation
they are about $1.33451$, $0.81302$ and $0.42796$.
To check the last digits, write the
Taylor series of $\ee^{ts}$ through degree $K=54$. For
$P=\sum p_{ij}X^iY^j$, put $B=\sum|p_{ij}|3^{i+j}$. When $6|t|<K+2$ the
discarded integral has modulus at most
\[
 B\frac{(6|t|)^{K+1}}{(K+1)!}\frac1{1-6|t|/(K+2)} .
\]
This follows by bounding the successive ratios of the tail. It avoids
subtracting large terms with negative powers of $t$ near the origin.

\begin{table}[!htb]
\centering
\caption{Outward rational bounds for the coefficients in \eqref{eq:face}.
Multiply the two right columns by $10^{-14}$.}
\label{tab:values}
\begin{tabular}{lrr}
\toprule
Representation & Lower endpoint & Upper endpoint\\
\midrule
Trivial & 133450963510092 & 133450963510093\\
Fundamental & 81301683274178 & 81301683274179\\
Adjoint & 42795528012899 & 42795528012900\\
\bottomrule
\end{tabular}
\end{table}

The calculation used 12\,469 labelled fibre counts at 47 primes from
277 to 571. They determine $H$ through degree 68. All 2\,145 monomials
$X^iY^j$ with $i+j\le64$ agreed with a separate tensor-product recursion
that adds one fundamental or dual representation at a time. Powers of
each of $3,5,7,11,101$ gave the same input coefficients. At seven the
algorithm used 146 digits and lift exponent 147. In a separate check
we compared 1\,826 Laurent coefficients of the Ward reduction, keeping
the angle symbolic. The shorter method of section~\ref{sec:short}
recovered 37 sewing scalars at seven. For six visits we formed the
matrix on all 90 ordered words with two letters of each colour.
Direct multiplication gave $P_2^2=P_2$ and $\Tr P_2=5$. The signed
cofactor calculation also agreed with the two-pair formula on all
$3^8=6\,561$ endpoint assignments. These tests are finite.

For the time comparison, the symmetric-power recurrence and the
sine formula gave identical rational answers in 6\,336 tests.
We also evaluated $Z,Z',Z''$ from \eqref{eq:known} with an outward
rational bound on the Taylor tail, using $K=4\beta$ at six integer
couplings. At $\beta=768$ and $p=4/5$ the adjoint one-step difference
$(r_{11}-k_{11})/\delta^3$ lies in $[0.0586214,0.0586215]$,
close to its limit $15/256$. A separate two-mode check inserts a matrix exchanging the
trivial and adjoint modes at each half step. At the same coupling
and $T=1$, the absolute error of the trivial-to-trivial entry,
divided by $\delta^2$, lies in $[0.0039803,0.0039804]$.
This is a finite test of the noncommuting comparison. On two
adjoining squares we also checked the rooted-loop multiplicity and
relative signs for all 128 edge sign assignments.

Lean verified that the four initial moments determine any solution of
the Ward recurrence, the formal period changes and the sharp lift
windows at positive precision index. The Ward recurrence itself
is a hypothesis in the first check. A separate Lean proof of
\eqref{eq:tensorbound} starts with the scalar multiplier bounds and
allows any finite number of factors and any nonnegative integer $q$.
The group identities, minimality, geometric interpretation, point-count
range and the scalar estimates for the electric comparison are
proved in the text. The
verification package lists the exact statements and includes an
independent kernel-check transcript.

OpenAI Codex (GPT-6, OpenAI) assisted with the mathematical analysis,
including the minimality argument, the collision-curve calculation and the bounds for the rational time step and its perturbations.
It was used to compare related formulas, derive independent checks and
implement the symbolic and formal calculations. The numerical entries
in table~\ref{tab:values} come from deterministic integer and rational
arithmetic in the supplied programs.

\section{Discussion and conclusion}

There are three separate counts in this problem. At a fixed real trace
two functions of the trace are needed. For the Wilson weight three
functions of the coupling are needed, and an orientation phase can
raise this number to four. A single input period suffices for the
Taylor coefficients because its changes of variable and coefficient
extractions are more general operations than linear combination over
$\CC(t)$.

For computation, the direct factorial formula in \eqref{eq:seam} is
much faster than counting fibres. The value of the arithmetic route
is that it supplies both the face and link data and permits an
independent check before the lattice sum.

The rational strip illustrates why two orientations matter.
Matching the first two radial moments makes the time evolution
accurate to second order. The imaginary trace then supplies
an obstruction that remains even if more real trace values are
allowed. This comparison fixes a time unit by matching one strand.
The open- and closed-path calculation identifies which interactions
survive on a fixed graph, with two free activity parameters.
A uniform bound on the weighted interaction norm is an additional
hypothesis for growing graphs. No spatial continuum limit is claimed.

\section*{Acknowledgments}
This work received no external funding. The author declares no
competing interests.

\noindent\textbf{AI disclosure.}
The author set the research question. OpenAI Codex (GPT-6) generated
most of the text and helped develop the proofs, find references,
write the programs and draw the figures. The author reviewed the
whole manuscript and checked and understood parts of the arguments
in detail. Section~\ref{sec:checks} describes what the symbolic and
formal calculations verify.

\section*{Data availability}
The equations and finite ranges are given in the text.
The programs, Lean proofs and verification logs are available
on Zenodo \cite{software}, version 1.0.0,
\href{https://doi.org/10.5281/zenodo.25431183}{10.5281/zenodo.25431183}.
\section*{Preprint license}
Copyright 2026 Luka Buttigan. This article is distributed under a
\href{https://creativecommons.org/licenses/by-nc-nd/4.0/}{Creative Commons
Attribution-NonCommercial-NoDerivatives 4.0 International
(CC BY-NC-ND) License}.

\bibliographystyle{unsrtnat}
\bibliography{sources}
\end{document}